\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=236mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}

\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-fourth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\irr}{\operatorname{irr}}
\newcommand{\dlog}{\mathrm{d}\log}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\Gm}{\mathbb G_{\mathrm m}}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\field}{\mathcal F}

\newcommand{\cost}{\mu}
\newcommand{\Sq}{\Phi}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={CGI 74 — Recovering Points and Tangent Vectors from Logarithmic Sine Measurements in \textdollar 4d+1\textdollar{} or \textdollar 4d+2\textdollar{} Readings}}
\title[CGI 74 --- Recovery from logarithmic sine measurements]{CGI 74 --- Recovering Points and Tangent Vectors\\
from Logarithmic Sine Measurements\\
in \(4d+1\) or \(4d+2\) Readings}
\subjclass[2020]{Primary 14E05, 14E08. Secondary 14N05, 14Q15, 05B35}
\keywords{Birational map, degree of irrationality, logarithmic differential, rational recovery, algebraic torus, complementary bases}
\begin{document}
\begin{abstract}
Let \(X\) be a smooth irreducible complex variety of dimension \(d>0\).
We determine the minimum number of readings of
\(d\log\sin(\pi f)\), for rational functions \(f\) chosen in advance,
that recover a general point and a common tangent vector by rational
operations. The minimum is \(4d+1\) for rational varieties and \(4d+2\)
for all other varieties. At \(4d+1\) readings the least possible
algebraic degree of the remaining ambiguity equals the degree of
irrationality of \(X\). In particular, five readings suffice on a
rational curve, while every curve of positive genus requires six.
We prove the lower bounds by successive residues and by
excluding birationality for a family of maps built from linear forms
and translated torus characters. Half-period pairs, a shifted sum
and a primitive element on a finite cover attain the bounds.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let \(P\) be an unknown point on a complex curve and \(v\) an unknown
tangent vector at \(P\). For a rational function \(f\), we measure
\begin{equation}\label{eq:obs}
 A_f(P,v)=\bigl(\dlog\sin(\pi f)\bigr)_P(v)
          =\pi\cot(\pi f(P))\,\dif f_P(v).
\end{equation}
On the elliptic curve \(w^2=x^3-x/9+1/16\), take the two points
\(P_\pm=(1/3,\pm1/4)\). Choose \(v_\pm\) with \(\dif x(v_\pm)=9\).
Differentiating the equation gives
\(2w\,\dif w(v_\pm)=(3x^2-1/9)\dif x(v_\pm)\), so
\(\dif w(v_\pm)=\pm4\). The four arguments
\(x,x+1/2,x^2/2,x^2/2+1/2\) give identical readings at the two
point--vector pairs. Even the fifth argument \(w\) gives \(4\pi\)
at both, since the cotangent and the velocity change sign together.

Now set \(h=w+x+x^2/2+1/4\). The sixth readings have opposite signs:
\[
 A_h(P_+,v_+)=16\pi\cot(8\pi/9)\approx-138.10,\qquad
 A_h(P_-,v_-)=8\pi\cot(7\pi/18)\approx9.15.
\]
This example tests one choice of arguments. We ask how many readings
are necessary even with the best choice, when the reconstruction
must use only rational operations at a general point.

The two arguments \(f\) and \(f+1/2\) give
\[
 A_f A_{f+1/2}=-\pi^2\bigl(\dif f_x(v)\bigr)^2.
\]
On the line, take \(f=x\) and \(g=x^2/2\). The quotient of the
two pair products is \(x^2\). Thus four measurements give \(x^2\) and the square of the velocity.
To recover the signs one can add the argument \(x+x^2/2+1/4\).
Section~\ref{sec:upper} proves that this fifth measurement suffices
on the line and explains why an elliptic curve requires one more.

\subsection{The minimum}
Let \(X\) be a smooth irreducible complex algebraic variety of
dimension \(d\ge 1\). Put \(K=\C(X)\) and \(\field=\C(TX)\).
Choose a finite list of nonconstant \(f_i\in K\) before taking the
measurements. Each \(A_{f_i}\) is evaluated at the same \((x,v)\).
A list \emph{recovers} \((x,v)\) if
\begin{equation}\label{eq:recover}
 \field\ \subseteq\ \C(A_{f_1},\ldots,A_{f_N}).
\end{equation}
We compare meromorphic functions on a common analytic open set
over which the \(f_i\) are regular. Equivalently, rational expressions
with complex coefficients recover birational coordinates of \(x\)
and the components of \(v\) in a rational frame. Write \(\cost(X)\)
for the least such \(N\).

\begin{thm}\label{thm:main}
For every \(X\) as above,
\[
 \boxed{\displaystyle
 \cost(X)=
 \begin{cases}
 4d+1 & \text{if \(X\) is rational},\\
 4d+2 & \text{if \(X\) is nonrational}.
 \end{cases}}
\]
In particular, the minimum is five on a rational curve and six
on a curve whose smooth projective model has positive genus.
\end{thm}
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Dimension & Rational \(X\) & Nonrational \(X\)\\
\midrule
Curves & 5 & 6\\
Surfaces & 9 & 10\\
Threefolds & 13 & 14\\
\bottomrule
\end{tabular}
\end{center}

The model permits addition, multiplication and division of the
values in \eqref{eq:obs}. The receiver has no separate access to
\(f_i(x)\), \(\dif f_i(v)\), derivatives of the observations or
values at other points. The use of germs specifies the identities
that the formulas must satisfy. Each formula uses only values at
one point. All statements concern identities of meromorphic functions.
A decoder can have exceptional denominators. Uniform recovery at every
ordinary point and conditioning near a pole are separate questions.

The common scaling \(v\mapsto t v\) multiplies all \(A_{f_i}\)
by \(t\). A recovered scalar of weight zero or one has a
homogeneous decoder of the same weight. Indeed, in an identity
\(P(tA)=t^j R\,Q(tA)\), compare coefficients at a power for which
the corresponding homogeneous part of \(Q\) is nonzero on \(A\).
This also identifies the curve formulation in terms of quotients
of tensor powers of one-forms.

\subsection{Two obstructions}
Write \(r\) for the rank of the subgroup of \(K/\C\) generated
additively by the classes of the \(f_i\). One exponential variable
per independent argument suffices to describe every phase.
Section~\ref{sec:phase} shows that recovery forces \(r\ge 2d\)
and \(N\ge 2d+r\). Equality at \(N=4d\) would give a birational
map of the following type.

\begin{thm}\label{thm:square}
Let \(m_1,\ldots,m_{2r}\in\Z^r\) be nonzero rows of rank \(r\ge1\),
and let \(\lambda_i\in\C^*\). Define \(H(t)=(t+1)/(t-1)\).
The rational map
\begin{equation}\label{eq:square}
 \Sq:\AAf^r\times\Gm^r\dashrightarrow\AAf^{2r},\qquad
 (p,Z)\longmapsto
 \bigl((m_i p)\,H(\lambda_i Z^{m_i})\bigr)_{i=1}^{2r}
\end{equation}
is never birational. Whenever it is dominant, its generic degree
is at least two.
\end{thm}

The same rows occur in both factors in \eqref{eq:square}.
For an unshifted list, simultaneous inversion of \(Z\) and
negation of \(p\) gives an immediate ambiguity. Arbitrary
translations can destroy this symmetry. The proof in
Section~\ref{sec:square} uses two independent top forms and
bounds their poles along every divisor of a hypothetical
rational target.

The next obstruction concerns the degree of irrationality
\[
 \irr(X)=\min_{u_1,\ldots,u_d}
    [K:\C(u_1,\ldots,u_d)],
\]
where the \(u_i\in K\) are algebraically independent. In particular
\(\irr(X)=1\) precisely when \(X\) is rational.

\begin{thm}\label{thm:residue}
Put \(L=K(v_1,\ldots,v_a,Z_1,\ldots,Z_b)\), with all variables
independent, and \(n=d+a+b\). Suppose \(y_1,\ldots,y_n\) are
algebraically independent products of integer powers of the
following two classes of nonzero functions.
\begin{enumerate}
\item elements of \(K^*\) and affine linear functions of \(v\)
over \(K\),
\item \(R(Z^m)\), with \(m\in\Z^b\setminus\{0\}\) and
\(R\in\C(t)\) regular and nonzero at both \(0\) and \(\infty\).
\end{enumerate}
Then
\begin{equation}\label{eq:res}
 [L:\C(y_1,\ldots,y_n)]\ \ge\ \irr(X).
\end{equation}
For every \(a,b\ge0\), equality is attained in this class.
\end{thm}

In particular, a birational map given by these products
forces \(X\) itself to be rational. The distinction is real.
Beauville, Colliot-Th\'el\`ene, Sansuc and Swinnerton-Dyer
\cite[p.~284]{BCSS} give a nonrational complex threefold
whose product with \(\AAf^3\) is rational. For any smooth model
of their example, the minimum in Theorem~\ref{thm:main} is
fourteen, whereas a rational threefold requires thirteen.
Section~\ref{sec:res} proves Theorem~\ref{thm:residue} by
taking residues one variable at a time.

\subsection{Context}
Algebraic compressed sensing treats identifiability through
the geometry of a measurement map. Breiding, Gesmundo,
Micha\l ek and Vannieuwenhoven \cite{BGMV} study measurement
counts and generic uniqueness for algebraic models. In
\eqref{eq:obs} the measurements are transcendental, and their
algebraic description ties the linear coefficients to the
characters. Coordinatewise multiplication places
\eqref{eq:square} in the setting of Hadamard products. Bocci,
Carlini and Kileel \cite{BCK} study, in particular, degrees of
images of products of linear spaces. Here the image of a
dominant square map is dense in affine space. The issue is the
degree of the map onto that image.

The phase separation below is an elementary exponential
independence argument. Ax \cite{Ax} gives a much broader
differential-algebraic theory. For the relation of
\eqref{eq:res} to degrees of irrationality, we use the
terminology of Bastianelli, De Poi, Ein, Lazarsfeld and Ullery
\cite{BDELU}. Their hypersurface theorem supplies a concrete
degree bound in Section~\ref{sec:applications}.

The same cotangent kernel with poles at \(1+840\Z\) occurs in
the study of transport along loops in \cite{H45} and in the
integer examples of \cite{H54}. Write
\[
 u(z)=\frac{\pi}{840}\cot\!\left(\frac{\pi(z-1)}{840}\right).
\]
Pulling \(u(z)\,\dif z\) back by \(z=1+840f\) gives
\[
 840u(1+840f)\,\dif f=\pi\cot(\pi f)\,\dif f=\dlog\sin(\pi f).
\]
Here we evaluate this differential on a single tangent vector.
The recovery problem uses no paths or transport data.

\section{Phases and velocities}\label{sec:phase}

Regard the symbols \(\dif f(v)\) as functions on \(TX\).
For a transcendence basis \(x_1,\ldots,x_d\) of \(K/\C\),
the \(\dif x_j\) form a basis of the rational cotangent space.
Thus, with \(v_j=\dif x_j(v)\),
\begin{equation}\label{eq:tangent}
 \field=K(v_1,\ldots,v_d),\qquad
 \dif f(v)=\sum_{j=1}^d(\partial_j f)v_j,
\end{equation}
where \(\partial_j\) extends \(\partial/\partial x_j\) uniquely
to the finite separable extension \(K/\C(x_1,\ldots,x_d)\).

\begin{lem}\label{lem:ind}
If \(G_1,\ldots,G_r\in K\) have \(\Z\)-linearly independent
classes modulo constants, the functions
\(Z_j=\exp(2\pi\ii G_j)\) are algebraically independent over
\(\field\).
\end{lem}
\begin{proof}
First work over \(K\). A polynomial relation would give a
linear dependence among exponentials \(\exp L_j\) for which
every difference \(L_j-L_k\), \(j\ne k\), is nonconstant in
\(K\). Choose a relation of minimal length and divide through
by one term to obtain
\(1+\sum_{j=2}^s q_j\exp H_j=0\), with \(q_j\in K^*\).
Apply each \(\partial_k\). Minimality forces
\(\dif H_j=-\dif q_j/q_j\) for every \(j\).

Such an equality is impossible. Restrict to an irreducible
algebraic curve meeting the common regular locus on which
\(H_j\) is nonconstant and \(q_j\) is nonzero as a function.
One can take a curve through a smooth point where
\(\dif H_j\ne0\) and \(q_j\ne0,\infty\), cut by general affine
linear sections in a local affine embedding. On the smooth
projective model of the curve, \(\dif H_j\) has a pole of
order at least two at a pole of \(H_j\). The logarithmic
differential on the other side has at most simple poles.
Finally, clearing denominators in the independent fiber
variables \(v_j\) and comparing their coefficients extends
the conclusion from \(K\) to \(\field\).
\end{proof}

Choose representatives \(G_j\) of an integral basis of the
subgroup of \(K/\C\) generated by the arguments. The subgroup
is free since it is finitely generated and torsion-free.
Write
\begin{align}
 f_i&=c_i+\sum_{j=1}^r m_{ij}G_j,\quad
 \lambda_i=\exp(2\pi\ii c_i),\quad p_j=\dif G_j(v),\label{eq:rows}\\
 Y_i&=\frac{A_{f_i}}{\pi\ii}
   =(m_i p)\,H(\lambda_i Z^{m_i}).\label{eq:normal}
\end{align}
The rows \(m_i\) generate \(\Z^r\). In particular, their
integral span is the whole character lattice in these
coordinates. The normalization in \eqref{eq:normal} changes
the sign in the pair identity to a plus sign.

\begin{prop}\label{prop:field}
If the list recovers \((x,v)\), then
\begin{equation}\label{eq:fields}
 \field=\C(p_1,\ldots,p_r),\qquad
 \C(Y_1,\ldots,Y_N)=\field(Z_1,\ldots,Z_r).
\end{equation}
Consequently \(r\ge 2d\) and \(N\ge 2d+r\).
\end{prop}
\begin{proof}
By Lemma~\ref{lem:ind}, the intersection of
\(\C(p)(Z)\) and \(\field\) is \(\C(p)\). This follows by
clearing a rational denominator in \(Z\) and comparing
one nonzero coefficient. Now use
\(\field\subseteq\C(Y)\subseteq\C(p)(Z)\).
With \(\ell_i=m_i p\) recovered, we have
\[
 \lambda_i Z^{m_i}=\frac{Y_i+\ell_i}{Y_i-\ell_i}.
\]
Here \(\ell_i=\dif f_i(v)\) is nonzero in the function field
since \(f_i\) is nonconstant. Taking integral products gives
every \(Z_j\), proving the second equality. The bounds
follow by taking transcendence degrees.
\end{proof}

\begin{rem}
Algebraic independence concerns functions. At an actual
point the phases are fixed by that point. Passing to
independent variables in \eqref{eq:normal} is valid for
testing rational identities. It supplies no extra values
to the receiver.
\end{rem}

\section{Degree under successive residues}\label{sec:res}

We give a field argument for Theorem~\ref{thm:residue}. We
use absolute differentials over \(\C\). At a prime divisor
of a smooth model, a rational function has the form \(t^k u\)
for a local parameter \(t\) and a unit \(u\). Therefore
\(\dlog(t^k u)=k\,\dif t/t+\dlog u\).
In a wedge of logarithmic differentials at most one factor
\(\dif t/t\) survives. A pole of a top form of this type
is simple and has nonzero residue, the restriction of the
coefficient of \(\dif t/t\) written on the left.

\begin{lem}\label{lem:degree}
Let \(L/\C\) be a function field of transcendence degree \(n\).
Suppose \(y_1,\ldots,y_n\) are algebraically independent and
\(\Omega=\bigwedge_i\dlog y_i\) has a pole at a prime divisor
with valuation \(\nu\) and residue field \(L_\nu\).
There is an invertible integral monomial change of coordinates
from \(y\) to \(w\) with
\[
 \nu(w_1)=e>0,\qquad \nu(w_j)=0\quad (j>1).
\]
For any such change the residues \(\overline w_2,\ldots,
\overline w_n\) are algebraically independent and
\begin{equation}\label{eq:ef}
 e\,[L_\nu:\C(\overline w_2,\ldots,\overline w_n)]
   \ \le\ [L:\C(y_1,\ldots,y_n)].
\end{equation}
\end{lem}
\begin{proof}
Some \(\nu(y_i)\) is nonzero. Integer row operations take
their column to \((e,0,\ldots,0)^{\mathsf T}\), with \(e\)
the positive greatest common divisor. The logarithmic wedge
changes by a sign, so its residue is
\(\pm e\bigwedge_{j>1}\dlog\overline w_j\).
This is nonzero and proves independence in characteristic zero.
In particular the restriction of \(\nu\) to \(\C(y)\) has
value group \(e\Z\) and residue field
\(\C(\overline w_2,\ldots,\overline w_n)\). Indeed, the
lowest power of \(w_1\) with nonzero coefficient in a
polynomial cannot cancel.

Lift a basis of the residue extension to units in \(L\).
These lifts are linearly independent over \(\C(y)\), by
dividing a putative relation by a coefficient of least
valuation and reducing. Multiplying the lifts by
\(1,t,\ldots,t^{e-1}\), with \(\nu(t)=1\), preserves
independence, since the valuations of the nonzero groups
lie in distinct classes modulo \(e\). This proves
\eqref{eq:ef}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:residue}]
Put \(\Omega=\bigwedge_i\dlog y_i\), a nonzero top form. We
first remove the variables \(Z\), and then the variables \(v\).

\smallskip
\noindent\emph{A torus variable.}
Assume \(b>0\). Factor out a fixed nonzero top form of
\(K(v)/\C\) from \(\Omega\). The remaining relative top
form in \(Z\) is a \(K(v)\)-linear combination of wedges
of \(b\) factors
\begin{equation}\label{eq:torusdiff}
 \dlog R(Z^m)
   =\left.\frac{tR'(t)}{R(t)}\right|_{t=Z^m}
       \sum_j m_j\,\dlog Z_j .
\end{equation}
The scalar coefficient on the right vanishes at \(t=0\)
and at \(t=\infty\). In a nonzero wedge the rows span
\(\C^b\). For each coordinate \(j\), some row has
\(m_j\ne0\). Its coefficient cancels the possible simple
pole at the generic point of \(Z_j=0\) or \(Z_j=\infty\).
All the other coefficients are regular there.

The canonical bundle of \((\PP^1)^b\) is
\(\mathcal O(-2,\ldots,-2)\), so this product has no nonzero
regular top form. Hence there is a pole in the torus.
It occurs on a component of \(Z^m=\alpha\)
with \(\alpha\in\C^*\). The pole also occurs in the absolute
form, since the base top form is a unit in the base directions
at the generic point of this divisor. After an integral
change of torus coordinates the component has equation
\(Z_1=\beta\) with \(\beta\in\C^*\). This step uses the
primitive vector on the ray of \(m\) and selects one component
if the original vector was divisible.

Apply Lemma~\ref{lem:degree}. Each \(\overline w_j\) for
\(j>1\) is a product of the same permitted kind in \(b-1\)
torus variables. To see this, divide each factor of order \(k\)
by \((Z_1-\beta)^k\)
before evaluating at \(Z_1=\beta\). A factor with nonzero
order depends only on \(Z_1\) and leaves a nonzero constant.
Every other phase factor restricts to a constant or to a
factor \(R(\gamma Z^{m'})\) with the same endpoint property.
The removed powers cancel in each unit \(w_j\). The new
residue field is \(K(v)(Z_2,\ldots,Z_b)\) in the changed
coordinates. Its degree over the residual readings has
not increased.

\smallskip
\noindent\emph{An affine variable.}
After iteration suppose \(b=0\), \(a>0\).
Write \(\Omega=g(v)\,\eta\wedge\dif v_1\wedge\cdots\wedge
\dif v_a\), where \(\eta\) is a nonzero top form of \(K/\C\).
The only possible finite poles of \(g\) are on the indicated
affine hyperplanes. Along a general ray \(v=t v^0\) its
order at infinity is at least \(a\). Indeed, each coefficient
of \(\dif v_j\) in the logarithmic differential of an affine
linear factor is \(O(t^{-1})\), while the coefficients in the
base directions are \(O(1)\). Each term contributing to
\(g\) uses exactly \(a\) vertical coefficients. This argument
uses degrees in \(t\) over \(K(v^0)\).

A nonzero polynomial cannot have this decay. Hence \(\Omega\)
has a pole on an affine hyperplane over \(K\). Choose affine
coordinates over \(K\) making that hyperplane \(v_1=0\).
The terms in the coordinate change involving base
differentials disappear upon wedging with \(\eta\).
Again Lemma~\ref{lem:degree} applies. The leading coefficients
of vanishing linear factors are in \(K^*\), and the other
factors restrict to nonzero affine linear functions or
elements of \(K^*\). This reduces \(a\) by one.

The final residue field is \(K\), with \(d\) algebraically
independent residual functions and degree bounded above by
the original degree. This proves \eqref{eq:res}. For equality
take functions realizing \(\irr(X)\), the \(a\) coordinates
\(v_j\), and the \(b\) functions \(H(Z_j)\). Each \(H\) is
invertible by a fractional linear transformation.
\end{proof}

\section{The square map}\label{sec:square}

We prove Theorem~\ref{thm:square}. We use \(\rho(S)\) for
the row rank of a subset \(S\) of the index set \(E\).
A basis is a set of \(r\) independent rows. In this section
\[
 \ell_i=m_i p,\qquad \chi_i=\lambda_i Z^{m_i},\qquad
 y_i=\ell_i H(\chi_i).
\]
Suppose for a contradiction that \(\C(y)=\C(p,Z)\).
The \(y_i\) are algebraically independent.

\subsection{Reduction to strict rank inequalities}
Expand the Jacobian determinant in the \(p\) and \(\log Z\)
directions, using \(Z_j\partial/\partial Z_j\) in the second
block. The two row blocks for index \(i\) are
\[
 H(\chi_i)m_i,\qquad \ell_i\chi_i H'(\chi_i)m_i .
\]
The determinant is nonzero. Some partition
\(E=B\sqcup C\) therefore consists of two bases. In
particular \(\abs S\le 2\rho(S)\) for every \(S\).

If a nonempty proper \(S\) has \(\abs S=2s\) with \(s=\rho(S)\),
change the torus basis so that its first \(s\) characters span
the saturated lattice
\(\Span_{\mathbb Q}\{m_i:i\in S\}\cap\Z^r\).
Use the corresponding linear coordinates on \(p\). All
\(y_i\) with \(i\in S\) then belong to the field of the first
\(s\) pairs of variables. That field is algebraic over
\(\C(y_i:i\in S)\), since both have transcendence degree
\(2s\). It lies in a purely transcendental extension of
\(\C(y_i:i\in S)\), obtained by adjoining the remaining
readings. It must equal \(\C(y_i:i\in S)\). This gives
a smaller birational square map.

For \(r=1\) one can make both exponents positive by replacing
\((m_i,\lambda_i)\) by \((-m_i,\lambda_i^{-1})\) where necessary.
The ratio \(y_1/y_2\) is a rational function of \(Z\) taking
the same finite nonzero value at \(0\) and at \(\infty\).
If constant it contradicts dominance. Otherwise it has
degree at least two. Adjoining \(y_2\), a free variable over
\(\C(Z)\), preserves that degree.

We may therefore take a counterexample of least rank, with
\(r\ge2\) and
\begin{equation}\label{eq:strict}
 \abs S<2\rho(S)\quad
   (\varnothing\ne S\subsetneq E).
\end{equation}
In particular, no two rows are parallel. We may also exclude a
common solution \(Z_*\) of \(\chi_i=1\) for all \(i\).
Otherwise
\[
 (p,Z)\longmapsto(-p,Z_*^2/Z)
\]
is a nonidentity involution fixing all readings, where the
torus operations are componentwise.

\subsection{Two forms}\label{sec:forms}
Fix an ordered partition \(B,C\) into bases. Express the rows
of \(B\) in the basis \(C\). Choose \(D\subseteq B\)
inclusion-minimal such that the union of their coordinate
supports is all of \(C\). This is possible because \(B\) spans.

\begin{lem}\label{lem:private}
No row indexed by \(C\) lies in the span of the rows in \(D\).
There are numbers \(0<\theta_i<1\), \(i\in C\cup D\), such that
\[
 u=\sum_{i\in C\cup D}\theta_i m_i\in\Z^r.
\]
\end{lem}
\begin{proof}
Each row in \(D\) has a coordinate in the basis \(C\) at which
it alone among the selected rows is nonzero. If a combination
of the selected rows equals one basis row, the private
coordinate of every contributing row must be the index of
that basis row. Only one row can contribute. This contradicts
the absence of parallel rows.

Take a general real combination of the expansions of the
rows of \(D\) in \(C\). It furnishes a dependence on \(C\cup D\)
with all coefficients nonzero, since every coordinate occurs.
Scale the dependence until every coefficient has absolute
value less than one. Adding one to each negative coefficient
gives the required \(\theta_i\).
\end{proof}

With \(\dif p=\bigwedge_{j=1}^r\dif p_j\) and
\(\dlog Z=\bigwedge_{j=1}^r\dlog Z_j\), put
\begin{equation}\label{eq:omega}
 \omega_B=
 \frac{Z^u\,\dif p\wedge\dlog Z}
 {\displaystyle\prod_{i\in B}\ell_i
  \prod_{i\in C}(\chi_i-1)\prod_{i\in D}(\chi_i+1)} .
\end{equation}
Interchange \(B\) and \(C\) and repeat the choices to get
\(\omega_C\). The forms are linearly independent over \(\C\).
For \(i\in B\), the first form has a pole along \(\ell_i=0\)
and the second is regular at its generic point.

We will show that, in the supposed coordinates \(y_i\), both
forms are constant multiples of \(\bigwedge_i\dlog y_i\).
The proof must control divisors on which several phases
approach \(1\) or \(-1\) at once.

\subsection{A weight inequality}\label{sec:weight}
For a real weight vector \(x\) on \(E\) write
\(x(S)=\sum_{i\in S}x_i\) and
\[
 b(x)=\max_{I\text{ a basis}} x(I).
\]
For any nested family of row sets there is a basis meeting
each set in its rank. Start with a basis of the smallest
set and extend it successively within the larger sets.

\begin{lem}\label{lem:weight}
Let \(L,M\) be nonnegative integral vectors with disjoint
supports and with \(\operatorname{supp}L\ne E\). Put
\begin{equation}\label{eq:weight}
 \Psi(a;L,M)=b(a)-a(B)+b(L+M)-L(C)-M(D).
\end{equation}
If \(L+M\ne0\), then \(\Psi(L-M;L,M)\ge1\). For \(w=0\)
or any signed coordinate vector, \(\Psi(L-M+w;L,M)\ge0\).
\end{lem}
\begin{proof}
For an integer level \(t\ge1\), put
\[
 P=\{i:L_i\ge t\},\qquad Q=\{i:M_i\ge t\},\qquad J=E\setminus Q.
\]
All the \(P\)'s and \(J\)'s together are nested since the
supports are disjoint. A basis meeting them in their ranks
simultaneously maximizes the positive counts and minimizes
the negative counts. Hence the level contribution to
\(b(L-M)\) is \(\rho(P)-r+\rho(J)\).
The sets \(P\cup Q\) also form a nested family as \(t\) varies,
so the level contribution to \(b(L+M)\) is \(\rho(P\cup Q)\).
The basis attaining the latter maximum can be different.

Thus \(\Psi(L-M;L,M)\) is the sum over the levels of
\begin{equation}\label{eq:level}
 \rho(P)+\rho(J)-r+\rho(P\cup Q)-\abs P
       +\abs{B\cap Q}-\abs{D\cap Q}.
\end{equation}
If \(P\ne\varnothing\), it is proper. The spans of \(J\)
and \(P\cup Q\) together span the whole row space and their
intersection contains the span of \(P\). Since \(D\subseteq B\),
\eqref{eq:level} is at least \(2\rho(P)-\abs P\ge1\).

If \(P=\varnothing\) and \(Q\cap C\ne\varnothing\), use
\[
 \rho(J)-r+\abs{B\cap Q}\ge0,\qquad
 \rho(Q)>\abs{D\cap Q}.
\]
The first follows from \(B\cap J\subseteq J\), and the
second from Lemma~\ref{lem:private}. If instead
\(\varnothing\ne Q\subseteq B\), then \(J\supseteq C\)
has rank \(r\), and \eqref{eq:level} is at least \(\abs Q\).
The empty level contributes zero.

Finally \(b(a)-a(B)\) is the maximum of the linear functions
\(a(I)-a(B)\), whose coefficients belong to \(\{-1,0,1\}\).
A signed unit change decreases this maximum by at most one.
When \(L=M=0\) nonnegativity is immediate.
\end{proof}

\subsection{Orders on the target}
Let \(\nu\) be the order along any prime divisor on
\(\mathcal Y=(\PP^1)^{2r}\) with coordinates \(y_i\).
Birationality lets us regard \(p,Z\) as rational functions
on \(\mathcal Y\). Put
\begin{align*}
 a_i&=\nu(\ell_i),& k_i&=\nu(\chi_i),& w_i&=\nu(y_i),\\
 L_i&=\max\{0,\nu(\chi_i-1)\},&
 M_i&=\max\{0,\nu(\chi_i+1)\}.&&
\end{align*}
We have \(a=L-M+w\). The supports of \(L,M\) are disjoint.
If every \(L_i>0\), both the \(k_i\) and the orders of all
\(Z_j\) vanish, by full row rank. Reduction gives a common
solution of \(\chi_i=1\) over the residue field, hence one
over \(\C\) by the Nullstellensatz. This case was excluded
above.

After collecting the torus denominators in \eqref{eq:omega},
the monomial contributes a correction
\begin{equation}\label{eq:delta}
 \delta=\sum_{i\in C\cup D}
       \bigl(\theta_i k_i-\min\{k_i,0\}\bigr)\ge0.
\end{equation}
It is a positive integer if some \(\nu(Z_j)\ne0\), since
\(C\) is a basis, every \(\theta_i\) is strictly between
zero and one, and \(u\) is integral.

\begin{lem}\label{lem:order}
For the order of the rational top form along this divisor,
\[
 \ord_\nu(\omega_B)+1\ \ge\ \Psi(a;L,M)+\delta .
\]
\end{lem}
\begin{proof}
Choose bases \(I,I'\) maximizing \(a(I)\) and
\((L+M)(I')\), respectively. For nonzero constants \(c,c'\),
\[
 \dif p=c\left(\prod_{i\in I}\ell_i\right)
        \bigwedge_{i\in I}\dlog\ell_i,\qquad
 \dlog Z=c'\bigwedge_{i\in I'}\dlog\chi_i.
\]
In the second wedge use
\[
 \dlog\chi_i=
 \frac{\chi_i-\epsilon}{\chi_i}
             \dlog(\chi_i-\epsilon)
 \quad\text{if }\nu(\chi_i-\epsilon)>0,\qquad
 \epsilon\in\{1,-1\}.
\]
The displayed coefficient contributes \(L_i+M_i\) whenever
it is used. The remaining wedge of logarithmic differentials
has order at least \(-1\). Finally
\[
 \nu(\chi_i-1)=\min(k_i,0)+L_i,\qquad
 \nu(\chi_i+1)=\min(k_i,0)+M_i .
\]
Subtracting the denominator orders in \eqref{eq:omega} gives
the assertion.
\end{proof}

At a coordinate zero or infinity on \(\mathcal Y\), \(w\) is
a signed coordinate vector, so Lemmas~\ref{lem:weight}
and~\ref{lem:order} allow at most a simple pole. At any other
prime divisor \(w=0\). If \(L+M\ne0\) or some \(Z_j\)
has nonzero order, the same lemmas give regularity.
Otherwise every \(\ell_i,Z_j,\chi_i-1,\chi_i+1\) is a
unit. The \(p_j\) are regular, being constant linear
combinations of the \(\ell_i\), and \eqref{eq:omega}
is directly regular.

The quotient of \(\omega_B\) by \(\bigwedge_i\dlog y_i\)
therefore has no divisorial poles on the smooth projective
variety \(\mathcal Y\). It is constant. The same reasoning
applies to \(\omega_C\), contradicting the independence in
Section~\ref{sec:forms}. This proves Theorem~\ref{thm:square}.

\section{Recovery by shifted sums}\label{sec:upper}

We now prove Theorem~\ref{thm:main}. Throughout this section
the readings are normalized as in \eqref{eq:normal}.

\subsection{Lower bounds}
By Proposition~\ref{prop:field}, \(N\ge4d\).
If \(N=4d\), then \(r=2d\) and the \(p_j\) are algebraically
independent. Equations \eqref{eq:normal} and \eqref{eq:fields}
would give a birational map of the type excluded by
Theorem~\ref{thm:square}. Thus \(N\ge4d+1\).

Suppose \(N=4d+1\). There are just two possibilities.
If \(r=2d\), the \(2d\) functions \(p_j\) generate
\(\field=K(v_1,\ldots,v_d)\) and are linear in \(v\).
Apply Theorem~\ref{thm:residue} with \(a=d\) and \(b=0\).
If \(r=2d+1\), the \(4d+1\) readings themselves are
algebraically independent and generate \(\field(Z)\).
Apply the same theorem with \(a=d\) and \(b=2d+1\).
In either case \(\irr(X)=1\). This proves the second
lower bound, including for stably rational varieties.

\subsection{Pairs and a single translation}
Fix a transcendence basis \(x_1,\ldots,x_d\) and set
\(K_0=\C(x_1,\ldots,x_d)\), \(s=2d\). Choose
\begin{equation}\label{eq:primary}
 G_{2j-1}=x_j,\qquad G_{2j}=x_j^2/2\qquad(1\le j\le d).
\end{equation}
Write \(U_k=\dif G_k(v)\) and \(Z_k=\exp(2\pi\ii G_k)\).
Thus \(U_{2j-1}=v_j\), \(U_{2j}=x_jv_j\), and
\[
 \field_0=K_0(v_1,\ldots,v_d)=\C(U_1,\ldots,U_s).
\]
In particular the \(U_k\) are independent. The \(G_k\) are
independent modulo constants over \(\Z\), so the \(Z_k\)
are independent over \(\field\).

Observe \(G_k,G_k+1/2\) for each \(k\). Denote the two
normalized outputs by \(Y_k,Y_k^+\). The equations
\begin{equation}\label{eq:pairs}
 Y_k=U_k H(Z_k),\qquad
 Y_kY_k^+=U_k^2,\qquad
 Z_k=\frac{Y_k+U_k}{Y_k-U_k}
\end{equation}
give the field
\[
 B=\C(U_1^2,\ldots,U_s^2,Y_1,\ldots,Y_s).
\]
The \(Y_k\) are independent over \(\field\) by the last
formula in \eqref{eq:pairs}. The extension
\(\field_0(Z)/B=\field_0(Y)/B\) has degree \(2^s\).
Its automorphisms make all independent sign changes
\begin{equation}\label{eq:flip}
 U_k\longmapsto\epsilon_k U_k,\qquad
 Z_k\longmapsto Z_k^{\epsilon_k},
 \qquad \epsilon_k\in\{1,-1\}.
\end{equation}

\begin{lem}\label{lem:poles}
Let \(Z_1,\ldots,Z_s\) be independent over a field containing
\(\C\). For \(q\in\C^*\) with \(q^2\ne1\), and nonzero
\(c,c'\) in the coefficient field, the identity
\[
 c\,H(qZ_1\cdots Z_s)=c'\,H(qZ^\epsilon)
\]
forces \(\epsilon=(1,\ldots,1)\) and \(c=c'\).
\end{lem}
\begin{proof}
The two pole divisors on the torus must agree. On
\(Z_1\cdots Z_s=q^{-1}\), the character \(Z^\epsilon\)
is constant only if all signs agree, by eliminating \(Z_s\).
For all negative signs its value is \(q\), which does
not give a pole. Equality of the coefficients follows.
\end{proof}

When \(X\) is rational we choose \(K_0=K\). Add the argument
\(\sum_k G_k+1/4\), whose output is
\[
 Y_*=\left(\sum_k U_k\right)H(\ii Z_1\cdots Z_s).
\]
By Lemma~\ref{lem:poles} no nonidentity sign change fixes
\(Y_*\). It follows that \(B(Y_*)=\field_0(Z)\), as desired.
This proves the \(4d+1\) upper bound. Any constant shift
\(c\) with \(\exp(4\pi\ii c)\ne1\) works. For a shift in
\(\frac12\Z\), simultaneous reversal of all the signs
fixes the last reading as well.

\subsection{A finite cover}
Suppose now that \(K\ne K_0\). Choose \(w\in K\) with
\(K=K_0(w)\) and put
\[
 V=\dif w(v),\qquad Z_0=\exp(2\pi\ii w).
\]
Since \(w\notin K_0\), its class is independent of the
\(G_k\) modulo constants over \(\Z\). In particular \(Z_0\)
is independent of the \(Z_k\) over \(\field\).

\begin{lem}\label{lem:primitive}
One has \(\field=\field_0(V)\).
\end{lem}
\begin{proof}
Take a finite normal closure of \(K/K_0\). Its automorphisms
commute with the unique extensions of the derivations
\(\partial_j\). If two conjugates of \(V\) agree, comparison
of the coefficients of the independent \(v_j\) shows that
the corresponding conjugates of \(w\) differ by a constant.
Indeed, an element annihilated by all \(\partial_j\) has
zero differential over \(\C\) and so belongs to \(\C\).
An automorphism carrying the first conjugate to the second
would then translate it by that constant. Finite order forces
the constant to vanish. Thus \(V\) has as many distinct
conjugates over \(\field_0\) as \(w\) has over \(K_0\).
\end{proof}

Use the same \(4d\) paired readings and add just
\begin{equation}\label{eq:twonew}
 w,\qquad w+\sum_{k=1}^sG_k+1/4.
\end{equation}
Their outputs are
\begin{equation}\label{eq:ED}
 E_0=V H(Z_0),\qquad
 Y_*=\left(V+\sum_k U_k\right)
         H\left(\ii Z_0\prod_k Z_k\right).
\end{equation}
Both velocity factors in \eqref{eq:ED} are nonzero. Vanishing of either would
make \(w\) or \(w+\sum G_k\) constant. By \eqref{eq:pairs} and
\(Z_0=(E_0+V)/(E_0-V)\), the field
\[
 L=\field(Z_1,\ldots,Z_s,Z_0)=\field(Y_1,\ldots,Y_s,E_0)
\]
is finite separable over \(B(E_0)\). The \(Y_k,E_0\) are
independent over \(\field\).

Let \(\sigma\) be an embedding of \(L\) over \(B(E_0)\)
into an algebraic closure that fixes \(Y_*\). It must act
as in \eqref{eq:flip} on the primary variables. Write
\(V'=\sigma V\). Both \(V\) and \(V'\) are algebraic over
\(\C(U_1^2,\ldots,U_s^2)\), so \(Z_1,\ldots,Z_s,E_0\)
are independent over the field generated by \(U,V,V'\).
In particular we may take the value at \(E_0=\infty\)
of the rational identity \(\sigma Y_*=Y_*\). Both
\((E_0+V)/(E_0-V)\) and \((E_0+V')/(E_0-V')\) take the
value one there. The result is
\[
 \left(V+\sum_k U_k\right)H\left(\ii\prod_k Z_k\right)
 =
 \left(V'+\sum_k\epsilon_k U_k\right)H(\ii Z^\epsilon).
\]
Lemma~\ref{lem:poles} now gives \(\epsilon_k=1\) for all
\(k\) and \(V'=V\). By Lemma~\ref{lem:primitive}, \(\sigma\)
is the identity on \(L\). The separable extension
\(L/B(E_0,Y_*)\) has just one embedding, hence degree one.
This proves the upper bound \(4d+2\) and finishes the
proof of Theorem~\ref{thm:main}.

\subsection{Rational formulas}
The use of embeddings yields a purely rational decoder.
For the finite cover, represent \(L\) over \(B(E_0)\) in
the basis
\[
 U_1^{e_1}\cdots U_s^{e_s}w^j,\qquad
 0\le e_k\le1,\quad 0\le j<[K:K_0].
\]
This is a basis by the sign extension and the pure
transcendence of \(Y,E_0\) over \(\field\). Arithmetic uses
\(U_k^2=Y_kY_k^+\), the relations
\(x_j=U_{2j}/U_{2j-1}\), and the minimal equation of \(w\).
Implicit differentiation of that fixed equation gives
a rational expression for \(V\) in the basis. If
\(D=[L:B(E_0)]\), the coordinate columns of
\(1,Y_*,\ldots,Y_*^{D-1}\) form an invertible matrix over
\(B(E_0)\). Solving for the columns of the desired
coordinates expresses them as polynomials in \(Y_*\)
with rational coefficients in the earlier outputs.
For the rational case omit \(E_0,w,V\). This construction
requires no choice of roots. Its matrix size can grow
exponentially in \(d\).

\section{Finite ambiguity and examples}\label{sec:applications}

\subsection{The minimum algebraic degree}
For any list define its \emph{algebraic degree} by
\begin{equation}\label{eq:ambiguity}
 D_X(f_1,\ldots,f_N)=[\field\,\C(Y):\C(Y)],
\end{equation}
and use \(+\infty\) when this extension is not finite. The
compositum in \eqref{eq:ambiguity} equals \(\field(Z)\)
even without recovery. Indeed, adjoining \(\field\) already
permits the character inversion in Proposition~\ref{prop:field}.
This degree counts the generic algebraic ambiguity of the
requested quantities. The analytic incidence conditions
\(Z_j=\exp(2\pi\ii G_j(x))\) can cut down an individual fiber.

Let \(D_N(X)\) be the minimum of \eqref{eq:ambiguity} over lists
of length \(N\). For \(r\ge1\), let \(\kappa_r\) be the least
generic degree of a dominant map \eqref{eq:square} whose
rows generate \(\Z^r\).

\begin{thm}\label{thm:degree}
For \(d=\dim X>0\),
\begin{align*}
 D_N(X)&=\infty &&(N<4d),\\
 D_{4d}(X)&=\kappa_{2d}\,\irr(X),&
       &2\le\kappa_{2d}\le 2^{2d},\\
 D_{4d+1}(X)&=\irr(X),\\
 D_N(X)&=1 &&(N\ge4d+2).
\end{align*}
\end{thm}
\begin{proof}
Finiteness forces
\[
 2d+r=\trdeg_{\C}\C(Y)\le\min\{N,2r\},
\]
because \(\C(Y)\subseteq\C(p,Z)\). Thus \(r\ge2d\).
When \(r=2d\), the entries of \(p\) must be independent, and
the intermediate field \(\C(p,Z)\) gives
\begin{equation}\label{eq:product}
 D_X=[\field:\C(p)]\, [\C(p,Z):\C(Y)] .
\end{equation}
The first factor is at least \(\irr(X)\) by
Theorem~\ref{thm:residue}. At \(N=4d\) the second is at
least \(\kappa_{2d}\), which is at least two by
Theorem~\ref{thm:square}. Independent half-period pairs
as in \eqref{eq:pairs} give \(\kappa_r\le2^r\).

Choose \(x_1,\ldots,x_d\) realizing \(\irr(X)\) and take
\(G\) from \eqref{eq:primary}. Then
\([\field:\C(U)]=[K:K_0]=\irr(X)\). A list
\(f_i=c_i+\sum_k m_{ik}G_k\) realizing a minimizing square
map has the required phase basis, since its rows generate
the lattice. All \(\lambda_i\ne0\) can be realized by
constant shifts. This attains equality in the \(4d\) formula.

For \(N=4d+1\) the only other possible rank is \(2d+1\).
In that case \(\trdeg_\C\C(Y)=N\), so
Theorem~\ref{thm:residue} applies directly to the readings
and gives the same lower bound \(\irr(X)\).
The paired construction with one shifted sum recovers
\(\field_0(Z)\) exactly, whether or not \(K=K_0\).
It attains \(\irr(X)\) by \eqref{eq:product}. For all
larger \(N\) use Theorem~\ref{thm:main} and retain the
recovering sublist.
\end{proof}

For a smooth projective curve the minimum degree at five
readings is therefore its gonality. For a very general smooth
hypersurface \(X\subset\PP^{d+1}\) of degree \(m\ge2d+1\),
the result of Bastianelli, De Poi, Ein, Lazarsfeld and Ullery
\cite[Theorem~C]{BDELU} yields
\[
 D_{4d+1}(X)=m-1,\qquad D_{4d+2}(X)=1.
\]
Thus a single additional reading can remove an arbitrarily
large algebraic degree in fixed dimension.
For example, on a very general smooth quintic surface in \(\PP^3\)
we have \(d=2\) and \(m=5\). The best degree drops from
\(D_9(X)=4\) to \(D_{10}(X)=1\), so \(\cost(X)=10\).
The number four measures the degree of a field extension.
A specific analytic fiber can have fewer than four points.

\subsection{Six readings on an elliptic curve}
We return to the example in the introduction, now using the normalized readings of \eqref{eq:normal}. Consider the smooth projective model of
\[
 w^2=x^3-\frac{x}{9}+\frac{1}{16}.
\]
Take \(x=1/3\), \(w=1/4\) and \(\dif x(v)=9\).
Implicit differentiation gives
\(\dif w(v)=(3x^2-1/9)\dif x(v)/(2w)=4\).
Use the list
\[
 x,\quad x+\tfrac12,\quad x^2/2,\quad x^2/2+\tfrac12,
 \quad w,\quad w+x+x^2/2+\tfrac14 .
\]
For \(\zeta=\exp(2\pi\ii/36)\), the first five normalized
values are
\[
 9H(\zeta^{12}),\quad 9H(\zeta^{30}),\quad
 3H(\zeta^2),\quad 3H(\zeta^{20}),\quad 4H(\zeta^9).
\]
The pair products give \(81,9\). In the algebraic model write
\(U_1=9a\), \(U_2=3b\), \(V=4c\), for signs \(a,b,c\).
Indeed \(x=b/(3a)\) gives \(w^2=1/16\) and \(w=ac/4\).
The last value is \(sH(\zeta^j)\), where
\[
 s=9a+3b+4c,\qquad j\equiv9+12a+2b+9c\pmod{36}.
\]
\begin{center}
\begin{tabular}{crr@{\qquad\qquad}crr}
\toprule
\((a,b,c)\)& \(s\)&\(j\)&\((a,b,c)\)&\(s\)&\(j\)\\
\midrule
\(+++\)&16&32&\(-++\)&\(-2\)&8\\
\(++-\)&8&14&\(-+-\)&\(-10\)&26\\
\(+-+\)&10&28&\(--+\)&\(-8\)&4\\
\(+--\)&2&10&\(---\)&\(-16\)&22\\
\bottomrule
\end{tabular}
\end{center}
The eight values of the final reading are distinct. To check this, note
that \(2^{18}\equiv-1\) and \(2^{12}\not\equiv1\pmod{109}\).
Thus \(2\) has order \(36\) modulo \(109\). Sending \(\zeta\)
to \(2\) gives a reduction of the cyclotomic integers under
which every displayed denominator stays nonzero. Reading down
the left block and then the right, the reductions are
\[
 40,\ 25,\ 69,\ 54,\qquad 101,\ 52,\ 20,\ 50.
\]
The supplementary program also checks distinctness over
\(\mathbb Q(\zeta)\). Only the first
two rows in the left block respect the original analytic
phases at their candidate points. They give the same first
five values, and the sixth distinguishes the two choices
of \(w\).

For these first five arguments, the basis in Section~\ref{sec:upper}
gives \([L:B(E_0)]=2^2\cdot 2=8\), since the projection to the
\(x\)-line has degree two. In contrast, the smallest generic degree
over all five-argument lists is two by Theorem~\ref{thm:degree}.
Indeed the projection realizes the gonality, since a curve of
genus one admits no map of degree one to \(\PP^1\).
The proof of generic recovery uses the entire
algebraic extension.

\subsection{A remaining degree problem}
For a single independent argument, \(\kappa_1=2\) by the
rank-one argument and a half-period pair. Determining
\(\kappa_r\) in higher ranks would make the second line of
Theorem~\ref{thm:degree} numerical. The question is whether
mixed characters can reduce the degree achieved by
independent pairs.

\subsection*{Computational verification}
The source archive includes the programs in \texttt{anc/}.
Run \texttt{python3 -B verify.py} there with SymPy installed.
The driver compares four sets of finite calculations with the
recorded JSON files and checks the two readings in the introduction
against the rational intervals in \texttt{analytic.txt}.
The file \texttt{replay.txt} records the run.
The general proofs are independent of these computations.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the Complex Geometry of Integers research program and selected the scope of this investigation.

OpenAI's ChatGPT and Codex assisted with the extension to complex varieties, the residue argument, the obstruction to birationality for the square map and the recovery constructions. They also assisted with the literature search, proof checks, verification software, examples and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}